\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{153E54}
\definecolor{teal}{HTML}{136765}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={A two-parameter hybrid large sieve for ideals in real quadratic fields},pdfauthor={Qian Feng}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\OO}{\mathcal O}
\newcommand{\q}{\mathfrak q}

\newcommand{\f}{\mathfrak f}
\newcommand{\aaI}{\mathfrak a}
\newcommand{\bbI}{\mathfrak b}
\newcommand{\NN}{\mathrm N}

\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\HH}{\mathcal H}
\newcommand{\calN}{\mathcal N}
\newcommand{\eps}{\varepsilon}
\newcommand{\llog}{\mathcal L}
\newcommand{\1}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Res}{Res}

\title{\color{ink}A two-parameter hybrid large sieve\\in real quadratic fields}
\author{\small Qian Feng}
\date{\small 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $K=\mathbb Q(\sqrt D)$ be a real quadratic field and let $\q$
be an integral ideal of norm $Q$.  We prove an unconditional hybrid
second moment for divisor-bounded sequences on ideals of norm about
$N$, summed over all unitary ray-class Hecke characters with real
archimedean frequency at most $U$ and integrated over a vertical
interval of length $T$.  The bound is
$N(N+\sqrt D\,QUT)$ up to an arbitrarily small power of the
parameters.  The proof reduces a pair of ideals to an element of
$\q$ and then reconstructs the two ideal norms from a signed factor
pair.  Both terms in the bound are sharp up to small powers.
As an application, a zero-free half-plane hypothesis for unitary
Hecke $L$-functions gives prime ideals and prime elements in two
simultaneously shrinking windows.  The exponent is explicit and the
conversion from ideals to elements is uniform in the residue class.
The unconditional theorem is the hybrid mean value estimate.  No
claim about the infinitude of real quadratic fields of class number
one is made.
\end{abstract}

\section{Statements and scope}
Let $K=\mathbb Q(\sqrt D)$, where $D>1$ is a positive fundamental
discriminant, and let $\OO$ be its ring of integers.  We write $h$
for the ordinary class number and $R$ for the regulator.  Fix the
embedding with $\sqrt D>0$ and write a bar for conjugation.  Put
\[
  t(\alpha)=\tfrac12\log|\alpha/\bar\alpha|,
  \qquad n(\alpha)=|\alpha\bar\alpha|.
\]
The positive ideal norm is denoted by $\NN$.  For an integral ideal
$\q$ write $Q=\NN\q$ and
$\varphi_K(\q)=|(\OO/\q)^\times|$, with the convention
$\varphi_K(\OO)=1$.

Let $H_\q^+$ be the narrow ray class group modulo $\q$ and the two
real places.  Let $R_\q^+$ be the positive generator of
$\{t(u):u\in\OO^\times, u>0, u\equiv1\pmod{\q}\}$,
and put $h_\q^+=|H_\q^+|$.  The exact sequence for the ray group
and the real quadratic class number formula give
\begin{equation}\label{eq:mass}
 h_\q^+R_\q^+=2hR\varphi_K(\q)
   =\sqrt D\,L(1,\chi_D)\varphi_K(\q)
   \ll \sqrt D\,Q\log(2D).
\end{equation}
For $U\ge1$, let $\HH_\q^+(U)$ be the set of restrictions to ideals
coprime to $\q$ of the characters $\lambda_k\psi$, where
$\psi\in\widehat H_\q^+$ and $k\in\mathbb Z$ satisfies
$|k|\le R_\q^+U$.  Here $\lambda_k$ has archimedean parameters
$\pm\pi k/R_\q^+$ on the two real places.  This is the natural
ray-character family, including imprimitive inductions once each.
The dual ray-group decomposition gives the exact count
\begin{equation}\label{eq:charcount}
 |\HH_\q^+(U)|=h_\q^+\bigl(2\lfloor R_\q^+U\rfloor+1\bigr),
\end{equation}
and the normalized frequency lattice has spacing $1/R_\q^+$.

\begin{theorem}[Hybrid mean value]\label{thm:hybrid_intro}
Let $U,T\ge1$, put $G=\sqrt D\,QUT$, and let
$|b_{\aaI}|\le\tau(\NN\aaI)^j$ with fixed $j\ge0$.  Then, for
every $N\ge1$ and every $\eps>0$,
\[
 \sum_{\lambda\in\HH_\q^+(U)}\int_{-T}^{T}
 \left|\sum_{\substack{N\le\NN\aaI<2N\\(\aaI,\q)=1}}
 b_{\aaI}\lambda(\aaI)(\NN\aaI)^{-iv}\right|^2\dd v
 \ll_{\eps,j}(NG)^\eps N(N+G).\label{eq:hybrid}
\]
The same bound holds when the integral is replaced by a sum over
$1$-separated ordinates, with the ordinates chosen independently for
each character.
\end{theorem}

For the prime-element application, let $H_\q$ be the ordinary ray
class group and $R_\q$ the positive generator of the corresponding
unit period.  If $C\in H_\q$, choose a reference ideal in $C$ and
write $t_C(\mathfrak p)$ modulo $R_\q$ for the resulting coordinate
of a prime ideal.  Put
\[
 \theta_C(I)=\sum_{\substack{[\mathfrak p]=C\\
       Y<\NN\mathfrak p\le Y(1+\Delta)\\
       (t_C(\mathfrak p)+R_\q\mathbb Z)\cap I\ne\varnothing}}
       \log\NN\mathfrak p,
\]
where a prime ideal is counted once for each lift of its coordinate in
$I$.  For $a\in(\OO/\q)^\times$, let
\[
 \Theta(a,I)=\sum_{\substack{(\alpha)\ {\rm prime},\\
       \alpha\equiv a\pmod{\q}\\
       Y<n(\alpha)\le Y(1+\Delta),\ t(\alpha)\in I}}
       \log n(\alpha).
\]

For $1/2\le b<1$, let $\mathcal Z(b)$ denote the assertion that
all nontrivial zeros of primitive unitary Hecke $L$-functions of real
quadratic fields, including the trivial character, satisfy
$\Re\rho\le b$.

\begin{theorem}[Prime elements under $\mathcal Z(b)$]\label{thm:cond}
Assume $\mathcal Z(b)$.  Fix $0<\delta<(3-2b)/4$.  There is
$\eta=\eta(b,\delta)>0$ such that, whenever $Y$ is sufficiently
large and
\[
 E:=\frac{\sqrt D\,Q}{\Delta w}
 \le Y^{(3-2b)/4-\delta},
 \qquad 0<\Delta,w\le1,
\]
one has, for every ray class $C$ and every interval $I$ of length
$w$,
\[
 \theta_C(I)=\frac{w\Delta Y}{h_\q R_\q}
 \left(1+O_{b,\delta}(Y^{-\eta})\right).
\]
If in addition $h$ is odd, $(\q,\bar{\q})=1$, and
$a\in(\OO/\q)^\times$, then
\[
 \Theta(a,I)=\frac{2w\Delta Y}{hR\varphi_K(\q)}
 \left(1+O_{b,\delta}(Y^{-\eta})\right).
\]
\end{theorem}

The number $b=0.8475127441296088$ quoted in Liu's work gives an
illustration of the conditional exponent.  That paper is used here
only as an external input for $\mathcal Z(b)$.  The comparison with
Gao's moving-window theorem and with the fixed-field sector results
of Baier--Roy, Khale--O'Kuhn--Panidapu--Sun--Zhang, Baier--Molla, and
Wang--Li concerns the dependence on $D$, the modulus, and the two
independent widths.  Those results are not re-proved here.  The
unconditional content of this paper is Theorem~\ref{thm:hybrid_intro}.

\section{Pairs of ideals and a hybrid second moment}
The field enters the pair count through a two-dimensional lattice
with one short coordinate of size $N/(\sqrt D\,U)$. In this section
all implied constants are independent of the field and the modulus.

For a fractional element $x$ which is a unit at every prime dividing
$\q$, the notation $x\equiv1\pmod{\q}$ means
$x-1\in\q\OO_{\mathfrak l}$ in each localization
$\OO_{\mathfrak l}$ with $\mathfrak l\mid\q$.  This is the usual
ray congruence for a quotient of two ideals coprime to $\q$.

\begin{lemma}[Pair count]\label{lem:pair}
Let $U,T,N\ge1$. Count triples $(\aaI,\bbI,\gamma)$ of integral
ideals of norms $m,n\in[N,2N)$ coprime to $\q$, and totally positive
$\gamma\in K^\times$ satisfying
\[
  \aaI=(\gamma)\bbI,\qquad \gamma\equiv1\bmod\q,\qquad
  |t(\gamma)|\le 1/U,\qquad |\log(m/n)|\le 1/T .
\]
For every $\eps>0$ their number is
\begin{equation}\label{eq:pair}
 \ll_\eps N^\eps\left(N+\frac{N^2}{\sqrt D\,QUT}\right).
\end{equation}
Fixed constant enlargements of the two widths are allowed.
\end{lemma}
\begin{proof}
The triples with $\gamma=1$ contribute $O(N\log(2N))$ by the
divisor bound on the number of ideals of a given norm.
For the other triples put $\alpha=n\gamma$.  Since
$\bbI\bar{\bbI}=(n)$, one has $n\bbI^{-1}=\bar{\bbI}$,
so $\alpha\in\OO$.  We have
\[
  (\alpha)=\aaI\bar{\bbI},\qquad
  \alpha\bar\alpha=mn,\qquad
  \alpha-\bar\alpha=y\sqrt D,\quad y\in\ZZ .
\]
The last assertion uses the integral basis of the maximal order.
Form the nonzero element
\begin{equation}\label{eq:coordinate}
  z=n(\gamma-1)(\bar\gamma+1)=m-n+y\sqrt D.
\end{equation}
Indeed $\gamma\ne1$ and $\bar\gamma>0$. At every prime of $\q$
we have $\gamma-1\in\q$ locally and $n(\bar\gamma+1)=\bar\alpha+n$
is integral. Hence $z\in\q$ globally. Writing $g=m-n$ we have
\[
 |g|\ll N/T,\qquad
 |y|\sqrt D=2\sqrt{mn}\,|\sinh t(\gamma)|\ll N/U.
\]
The pairs $(g,y)\in\ZZ^2$ with $g+y\sqrt D\in\q$ form a lattice
of index at least $Q/2$, since $[\OO:\ZZ[\sqrt D]]=2$.
In a box $[-A,A]\times[-B,B]$ this lattice has
$O(1+A+B+AB/Q)$ points. To see this, take the convex hull of
its points in the box. In the two-dimensional case triangulate
using every point as a vertex. Each triangle has area at least
$Q/4$, and the number of vertices is at most the number of
triangles plus two. In the collinear case the spacing is at least
one. Thus the number of possible $z$ is
$O(N+N^2/(\sqrt D\,QUT))$.

The reconstruction is essential when $T$ and $U$ are very different.
Let $d_\pm=n(\gamma\pm1)(\bar\gamma\pm1)$. These are signed
integers and
\begin{align}
 d_\pm&=m+n\pm\Tr\alpha,&
 d_+d_-&=g^2-Dy^2\ne0. \label{eq:dpm}
\end{align}
The product has absolute value $O(N^2)$, so there are
$O_\eps(N^\eps)$ signed factor pairs. Each gives $m+n$ and
$\Tr\alpha$. Together with $g,y$ these recover $m,n,\alpha$ and
$\gamma$. Finally $\aaI$ divides $(\alpha)$ of norm $mn$, and
$\bar{\bbI}$ is then determined. There are $O_\eps(N^\eps)$
such ideal divisors, since at most two prime ideals lie over
each rational prime. Adjusting $\eps$ proves \eqref{eq:pair}.
\end{proof}

\begin{remark}
Both the diagonal and very anisotropic boxes are relevant.
In particular the proof permits $y=0$ and also $g=0$ separately.
It does not require $\q$ to be primitive, odd or unramified.
Total positivity prevents $(g,y)=(0,0)$ from leaving an extra
case $\gamma=-1$.
\end{remark}

For the proof of Theorem~\ref{thm:hybrid_intro}, write
$H^+=H_\q^+$, $h^+=h_\q^+$ and $R^+=R_\q^+$.  The exact
sequence for the narrow ray group gives the character decomposition
used below.  For each $k\in\mathbb Z$ choose an extension
$\lambda_k$ of the character
$(\gamma)\mapsto e(kt(\gamma)/R^+)$ on totally positive principal
ray ideals.  The extensions form a torsor under $\widehat H^+$.
Consequently the characters in $\HH_\q^+(U)$ are precisely the
products $\lambda_k\psi$ with $\psi\in\widehat H^+$ and
$|k|\le R^+U$.
Distinct $k$ give distinct characters because their values on
positive elements congruent to one modulo $\q$ have distinct
nonzero frequencies tending to zero.  This is the standard exact
sequence construction of the ray-character family and avoids any
choice of generators outside the principal ray subgroup.

\begin{proof}[Proof of Theorem~\ref{thm:hybrid_intro}]
Choose a nonnegative Schwartz function $F$ majorizing one on
$[-1,1]$, whose Fourier transform in the convention $e(-xy)$
has support in $[-1/(2\pi),1/(2\pi)]$. For example, square the
absolute value of the inverse transform of a sufficiently small
nonnegative smooth bump about zero and rescale the amplitude.
Insert $F(v/T)$ and $F(k/(R^+U))$, extending both ranges.
After expanding, orthogonality over $\psi$ forces
$\aaI=(\gamma)\bbI$ with a totally positive ray generator.
The vertical integral is $O(T)$ and vanishes unless
$|\log(m/n)|\le1/T$. Poisson summation gives
\[
 \sum_k F(k/(R^+U))e(kt(\gamma)/R^+)
 = R^+U\sum_{l\in\ZZ}\widehat F\big(U(lR^+-t(\gamma))\big).
\]
Every nonzero term corresponds to a ray generator with
$|t|\le1/U$ after multiplication by a unit. Distinct $l$ give
distinct generators. By Lemma~\ref{lem:pair}, the integral sum is
\[
 \ll_{\eps,j} h^+R^+UT N^\eps
          \left(N+N^2/(\sqrt D\,QUT)\right).
\]
Use \eqref{eq:mass}. For separated ordinates apply the elementary
one-dimensional Sobolev bound on disjoint intervals of radius
$1/2$ after multiplying the polynomial by $N^{iv}$. Its derivative
inserts $-i\log(\NN\aaI/N)$, a bounded coefficient. Apply the
integral result at $T+1$ to both polynomials.
\end{proof}

\subsection{Sharpness and the role of the coefficient condition}
\begin{proposition}\label{prop:sharp}
Let $\mathcal V(N)$ be the supremum of the integral in
\eqref{eq:hybrid}, including the sum over characters, over
$|b_{\aaI}|\le1$. Fix $\xi>0$. For all sufficiently large $DQ$
in terms of $\xi$ and every $N\ge\sqrt D\,(DQ)^\xi$, we have
\[
  \mathcal V(N)\gg_{\eps,\xi}(DQ)^{-\eps}N(N+G).
\]
The implied lower bound is ineffective. In contrast, for arbitrary
coefficients an estimate with right side
$(NG)^\eps(N+G)\sum_{\aaI}|b_{\aaI}|^2$ and constant depending
only on $\eps$ is false.
\end{proposition}
\begin{proof}
Let $M_\q(N)$ be the number of ideals in the dyad prime to $\q$.
We claim $M_\q(N)\gg_{\eps,\xi} N(DQ)^{-\eps}$ in the stated
range. The coefficients of $\zeta_K$ are $1*\chi_D$.
For $x\ge\sqrt D$, split the character variable at
$Z=x^{1/2}D^{1/4}$. The part up to $Z$ contributes
$x\sum_{d\le Z}\chi_D(d)/d+O(Z)$. Completing this sum costs
$O(x\sqrt D\log(2D)/Z)$ by P\'olya--Vinogradov and partial
summation. For larger $d$ sum over the other variable first,
using the same character sum estimate on each interval,
at the same cost. The resulting error
$O(x^{1/2}D^{1/4}\log(2D))$ is also valid when $0<x<\sqrt D$
by the divisor bound in mean and $L(1,\chi_D)\ll\log(2D)$.
This argument works for either endpoint convention.
Inclusion-exclusion over ideal divisors of $\q$ gives
\[
 M_\q(N)=N L(1,\chi_D)\frac{\varphi_K(\q)}{Q}
      +O_\nu\big(N^{1/2}D^{1/4}(DQ)^\nu\big).
\]
Indeed the number of squarefree ideal divisors is
$O_\nu(Q^\nu)$ for every $\nu>0$. Siegel's lower bound and
$\varphi_K(\q)/Q\gg_\nu Q^{-\nu}$ prove the claim, taking $\nu$
small compared with $\xi$ and $\eps$.

For independent random signs the expected integral sum is
$2T|\HH_\q^+(U)|M_\q(N)$. Since
$|\HH_\q^+(U)|=h^+(2\lfloor R^+U\rfloor+1)$, \eqref{eq:mass}
and the same lower bounds give the term $NG$ up to the stated
loss. For coefficients all equal to one, the trivial character
alone contributes $\gg M_\q(N)^2$ on $|v|\le1/2$: after rotation
by $N^{iv}$ every summand has real part at least
$\cos((\log 2)/2)$. Taking the larger lower bound proves the
first assertion.

For the last assertion take $\q=\OO$, $U=T=1$, $N=\sqrt D$ and
support coefficients of value one on the rational ideals $(l)$
with $l$ a positive integer and $N\le l^2<2N$. Every character
in the family is one on these ideals, so the same small-$v$
argument gives $\gg_\nu D^{-\nu}\sqrt D\,N$ on the left.
The proposed bound is $O_\eps((NG)^\eps N^{3/2})$, a contradiction
as $D\to\infty$ for small fixed $\nu,\eps$.
\end{proof}

\section{A density estimate uniform in the field}\label{sec:density}
Let $\calN_\q(\sigma;U,T)$ count, with multiplicity, the nontrivial
zeros $\rho=\beta+i\gamma$ with $\beta\ge\sigma$, $|\gamma|\le T$
of the primitive functions inducing the members of $\HH_\q^+(U)$.
We use the standard functional equation and elementary vertical
strip bounds for Hecke functions \cite[Chapters 5 and 10]{IK}.
A character of conductor $\f$ and frequency $\tau=\pi k/R^+$
has completed function
\[
  \Lambda(s,\lambda)=(D\NN\f)^{s/2}
    \Gamma_{\RR}(s+e_1+i\tau)\Gamma_{\RR}(s+e_2-i\tau)
       L(s,\lambda),\qquad
    \Gamma_{\RR}(s)=\pi^{-s/2}\Gamma(s/2)
\]
with $e_i\in\{0,1\}$, up to interchange of the two signs.
The opposite parameters preclude a pole from any nontrivial norm
twist. Only the trivial character has a pole at one.
There are $O(\log(2D\NN\f(2+U+|v|)))$ zeros in a unit interval
about $v$, by the local zero count, or Jensen's formula centered
at $2+iv$ after removal of a possible pole.

\begin{proposition}\label{prop:density}
For $0\le d\le1/2$, $G=\sqrt D\,QUT$, and every $\eps>0$,
\begin{equation}\label{eq:density}
 \calN_\q(1-d;U,T)\ll_\eps G^{4d/(1+2d)+\eps}.
\end{equation}
\end{proposition}

We first collect the mean values needed in the proof. Group the
characters by exact finite conductor $\f\mid\q$. On this group we
use the primitive characters, now evaluated on ideals prime to
$\f$. They form a subset of $\HH_\f^+(U)$ since the physical
frequency is unchanged and is integral in units of the reciprocal
new period. In the mean value bounds we may enlarge $\NN\f$ to $Q$. Summing
over $\f$ costs at most $O_\eps(Q^\eps)$.

Let $M_\lambda(s;Z)$ and $B_\lambda(s;Z)$ be the parts of
$1/L(s,\lambda)$ of ideal norms $\le Z$ and $>Z$, respectively.
The coefficients on ideals are $\mu_K(\aaI)\lambda(\aaI)$,
extended by zero at noncoprime ideals. Write
$\llog=\log(3G)$, $s_1=1+\xi$ with $0<\xi<1/8$ fixed.
\begin{lemma}\label{lem:means}
Write $\mathcal M(F)=\sum_\lambda\int_{-T-\llog^2}^{T+\llog^2}
|F_\lambda(v)|^2\dd v$, over the primitive functions just described.
Then
\begin{align*}
 \mathcal M\big(B_\lambda(s_1+iv;G)\big)&\ll_{\eps,\xi} G^\eps,\\
 \mathcal M\big(M_\lambda(1/2+iv;G)\big)
  +\mathcal M\big(L(1/2+iv,\lambda)\big)&\ll_{\eps,\xi} G^{1+\eps}.
\end{align*}
\end{lemma}
\begin{proof}
The enlarged height changes $G$ by at most a logarithmic factor.
For a block of ideal norms in $[N,2N)$ with $N\ge G$,
Theorem~\ref{thm:hybrid_intro} gives at $s_1$ a bound
$\ll_\nu (NG)^\nu N^{-2\xi}$ for the squared norm, for every
fixed $\nu>0$, absorbing divisor and logarithmic losses.
Taking $\nu<\min(\xi,\eps/4)$ makes the sum of the square roots
over dyadic blocks converge. The blocks of the head on the critical line cost at most
$O_\nu(G^{1+3\nu})$ each. The triangle inequality for the
mean square norm gives the two assertions for these choices.

For the last bound, put $s=1/2+iv$. Use the smooth approximate
functional equation obtained by integrating
$\Lambda(s+z,\lambda)e^{z^2}/z$ on $\Re z=2$, shifting to $-2$
and applying the functional equation. After division by the
conductor and gamma factors at $s$, the first weight for an ideal
of norm $n$ is
\[
 \frac{1}{2\pi i}\int_{(2)}
   \frac{e^{z^2}}z\,\frac{(D\NN\f)^{z/2}}{n^z}
   \prod_{j=1}^2\frac{\Gamma_\RR(s+z+e_j+i\tau_j)}
                           {\Gamma_\RR(s+e_j+i\tau_j)}\dd z ,
 \qquad (\tau_1,\tau_2)=(\tau,-\tau).
\]
The dual sum has a factor of modulus one and conjugate data.
In the trivial case the two extra residues at $s+z=0,1$ are
$O(D^{1/4}\log(2D)e^{-v^2/2})$ after normalization, by
$\Res_{s=1}\zeta_K(s)=L(1,\chi_D)$, the functional equation and
Stirling's formula. Their squared integral is acceptable.

On $\Re z=u>0$ the factor before $n^{-z}$, including $e^{z^2}/z$,
is
\[
  \ll_u \big(\sqrt{DQ}\,(2+T+\llog^2+U)\big)^u
                         e^{-|\Im z|^2/2}
  \ll_u (G\llog^2)^u e^{-|\Im z|^2/2}.
\]
This follows from Stirling's formula separately at the two real
places, also when one imaginary part is bounded. Taking $u$ large
in terms of a small fixed $\nu>0$ truncates at $G^{1+\nu}$ with
error $O_\nu(G^{-10})$. Move the weight integral for the retained
terms to $u=\nu$. For fixed $z$, the variable factors outside
the polynomial are bounded by the last display.  The polynomial
has coefficients $(\NN\aaI)^{-1/2-z}$ independent of $\lambda,v$.
On each dyad remove $N^{-1/2}$ and apply
Theorem~\ref{thm:hybrid_intro}, with the slightly enlarged height.
Integrating by the triangle inequality and summing the dyads gives
$O_\nu(G^{1+O(\nu)})$ for the squared norm, also for the dual sum.
Choose $\nu$ sufficiently small.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:density}]
Use $s_1=1+\xi$ as in Lemma~\ref{lem:means}. We can suppose
$d\le1/2-\xi$.  Closer to $1/2$ the local zero count and
\eqref{eq:mass} suffice, for $\xi$ small in terms of $\eps$.
For the trivial character first discard and count trivially the
$O(\llog^3)$ zeros with $|\gamma|\le\llog^2$. For each other
zero use Mellin inversion at $2\le V\le G^2$:
\begin{align}
 e^{-1/V}
 &=\frac1{2\pi i}\int_{(s_1)}
   L(s,\lambda) B_\lambda(s;G)\Gamma(s-\rho)V^{s-\rho}\dd s
       \notag\\
 &\quad+\frac1{2\pi i}\int_{(1/2)}
   L(s,\lambda) M_\lambda(s;G)\Gamma(s-\rho)V^{s-\rho}\dd s
       +O(G^{-10}).\label{eq:detector}
\end{align}
Initially both integrals are on the right line, where
$L(M+B)=1$. The zero cancels the pole at $\rho$ on shifting the
second integral. A possible residue at one is negligible because
$|\gamma|>\llog^2$ for the retained zeros of the trivial character.
Stirling's formula allows truncation at $|v-\gamma|\le\llog^2$
with negligible error by polynomial strip bounds.

For a zero detected by the first integral, square its bound,
using $|L(s_1+iv)|\le\zeta(s_1)^2$. For a zero detected by the
second, use the first power. Summing over zeros costs at most
$O(\llog^3)$ overlaps per character at a given $v$. Apply
Cauchy--Schwarz to $LM$ in the second integral and
Lemma~\ref{lem:means} to both contributions. With arbitrarily
small losses, this gives
\[
 \calN_\q(1-d;U,T)
 \ll_\xi G^{O(\xi)}\left(V^{2d}+G V^{-1/2+d}\right).
\]
Choose $V=G^{2/(1+2d)}$ and then take $\xi$ small in terms of
$\eps$. Bounded $G$ is covered by enlarging the constant.
\end{proof}

\section{Prime elements under a zero-free half-plane}
We prove Theorem~\ref{thm:cond}.  The argument is included to make
clear exactly where the external hypothesis enters.

Choose $\kappa>0$ so small that $4\kappa<\delta/4$, put
$ r=Y^{-\kappa}$, and set
\[
 U=Y^{2\kappa}/w,\qquad T=Y^{2\kappa}/\Delta,
 \qquad G=EY^{4\kappa}.
\]
The condition in Theorem~\ref{thm:cond} gives
$G\le Y^{a+4\kappa}$ with $a=(3-2b)/4-\delta$.
The density estimate of Proposition~\ref{prop:density}, together
with $\mathcal Z(b)$, gives
\begin{equation}\label{eq:conditional_zero_sum}
 \sum_{\lambda\in\HH_\q^+(U)}
 \sum_{\substack{\rho_\lambda=\beta+i\gamma\\
          |\gamma|\le T}}Y^{\beta-1}
 \ll_{b,\delta}Y^{-c_0}
\end{equation}
for some $c_0>0$, after deleting the pole of the trivial character.
Indeed, writing $d=1-\beta$, the contribution of a dyadic strip is
bounded by a power of $Y$ with exponent
\[
 d\left(\frac{4(a+4\kappa)}{1+2d}-1\right)+O(\eps).
\]
Here $d\ge1-b$ and the displayed exponent is negative uniformly
once $\kappa$ and $\eps$ are chosen small in terms of
$\delta$ and $b$.

Let $F_\pm$ be smooth upper and lower Mellin brackets for the
indicator of $(1,1+\Delta]$, with transition scale $r\Delta$.
Let $V_\pm$ be corresponding Fourier brackets for $I$, with
transition scale $rw$.  Their transforms satisfy, uniformly on the
strip used below,
\[
 |\widetilde F_\pm(u+iv)|\ll_j\Delta(1+r\Delta|v|)^{-j},
 \qquad
 |\widehat V_\pm(x)|\ll_j w(1+rw|x|)^{-j},
\]
and $\widetilde F_\pm(1)=\Delta(1+O(r))$,
$\widehat V_\pm(0)=w(1+O(r))$.

For the ordinary ray group, choose $\lambda_k$ by the same
extension construction on principal ideals congruent to one modulo
$\q$, now with period $R_\q$.  Fourier expansion and ray-class
orthogonality give, for a reference ideal $\bbI_C$,
\begin{align}
 &\sum_{[\aaI]=C}\Lambda_K(\aaI)F(\NN\aaI/Y)
       \sum_{m\in\ZZ}V(t_C(\aaI)+mR_\q) \\
 &\quad=\frac1{h_\q R_\q}
  \sum_{|k|\le R_\q U}\widehat V(k/R_\q)
  \sum_{\psi\in\widehat H_\q}
  \overline{(\lambda_k\psi)(\bbI_C)}
  \Psi(\lambda_k\psi,F)+O(Y^{-10}),\label{eq:conditional_fourier}
\end{align}
where
\[
 \Psi(\lambda,F)=\sum_{(\aaI,\q)=1}
       \Lambda_K(\aaI)\lambda(\aaI)F(\NN\aaI/Y).
\]
The tail in $k$ is negligible by the rapid decay of $\widehat V$.
The smoothed explicit formula is
\begin{equation}\label{eq:conditional_explicit}
 \Psi(\lambda,F)=\1_{\lambda=1}Y\widetilde F(1)
 -\sum_{|\Im\rho_\lambda|\le T}
       Y^{\rho_\lambda}\widetilde F(\rho_\lambda)
 +O_{b,\delta}(Y^{1-c_4}),
\end{equation}
where the error is uniform for the retained characters.  Euler factors
at primes dividing $\q$ and the trivial zeros contribute only
polylogarithmic terms because $\sqrt DQ\le Y^{(3-2b)/4-\delta}$.
The zero sum in \eqref{eq:conditional_explicit} is
$O(w\Delta Y^{1-c_5})$ after \eqref{eq:conditional_zero_sum}.
Higher prime powers contribute
\[
 O\left(\frac{w\Delta Y}{h_\q R_\q}
       \frac{G}{T\Delta}Y^{-1/2}\log^3(2Y)\right),
\]
which is smaller by a fixed power of $Y$ since
$G\le Y^{a+4\kappa}$ and $a+4\kappa<1/2$.
The two brackets therefore give
\[
 \theta_C(I)=\frac{w\Delta Y}{h_\q R_\q}
       \left(1+O_{b,\delta}(Y^{-\eta})\right).
\]

It remains to pass from ideals to elements.  Suppose that $h$ is
odd and $(\q,\bar{\q})=1$.  A character fixed by conjugation has archimedean frequency $0$,
since conjugation changes the sign of the frequency.  Its finite
conductor divides both $\q$ and $\bar{\q}$, so it is an
unramified class character.  Conjugation inverts an ordinary class
character, and oddness of $h$ forces such a character to be trivial.
This is the only place where the oddness assumption is used.
If $s_\q$ is the size of the image of $\{\pm1\}$ in
$(\OO/\q)^\times$ (and $s_\OO=1$ by convention), then
\[
 h_\q R_\q=\frac{hR\varphi_K(\q)}{s_\q},
 \qquad
 \Theta(a,I)=\frac2{s_\q}
   \theta_C(I-t(\beta)),
\]
where $\beta$ is any integral lift of $a$ and $C=[(\beta)]$.
Substitution proves the second formula of Theorem~\ref{thm:cond}.
\qed

\begin{remark}
The proof uses no exceptional-set statement across discriminants.
The recent zero-free half-plane result of Liu is an admissible
external input for $\mathcal Z(b)$, while Theorem~\ref{thm:hybrid_intro}
and the pair-count lemma are proved here.
\end{remark}


\begin{thebibliography}{99}
\raggedright
\bibitem{BM} S. Baier and E. A. Molla,
\emph{A Bombieri--Vinogradov theorem for sectors in real quadratic
number fields}, Acta Arith. (2026),
\href{https://doi.org/10.4064/aa250903-19-5}{doi:10.4064/aa250903-19-5}.
\bibitem{BR} S. Baier and S. Roy,
\emph{A note on the distribution of prime ideals in real quadratic fields},
\href{https://arxiv.org/abs/2307.03513}{arXiv:2307.03513}, Theorem 3.
\bibitem{Feng} Q. Feng, \emph{Regulators near a square and small odd
class numbers from bounded prime clusters},
\href{https://hexagonmath.org/2612.03883v1}{Hexagon 2612.03883v1},
Corollary 16.1 and Proposition 17.1.
\bibitem{Gao} Z. Gao, \emph{Prime elements in moving windows over real
quadratic fields},
\href{https://hexagonmath.org/2612.05057v3}{Hexagon 2612.05057v3}.
\bibitem{Huxley} M. N. Huxley, \emph{On the difference between
consecutive primes}, Invent. Math. \textbf{15}, 164--170,
\href{https://doi.org/10.1007/BF01418933}{doi:10.1007/BF01418933}.
\bibitem{IK} H. Iwaniec and E. Kowalski,
\emph{Analytic Number Theory}, AMS Colloquium Publications 53, 2004.
\bibitem{KOPSZ} T. Khale, C. O'Kuhn, A. Panidapu, A. Sun and S. Zhang,
\emph{A Bombieri--Vinogradov theorem for primes in short intervals
and small sectors},
\href{https://arxiv.org/abs/2008.09677}{arXiv:2008.09677}.
\bibitem{Liu} B. Liu, \emph{Prime factors in sextic averages and
a zero-free half-plane for unitary Hecke $L$-functions},
\href{https://hexagonmath.org/2612.04836v3}{Hexagon 2612.04836v3}.
Used only to illustrate the hypothesis of Theorem~\ref{thm:cond}.
\bibitem{Maynard} J. Maynard, \emph{Dense clusters of primes in subsets},
\href{https://arxiv.org/abs/1405.2593v2}{arXiv:1405.2593v2}.
\bibitem{Neukirch} J. Neukirch, \emph{Algebraic Number Theory},
Grundlehren der mathematischen Wissenschaften 322, Springer, 1999.
\bibitem{PT} A. Pascadi and J. Thorner,
\emph{Large sieves for $\mathrm{GL}_n$ and applications},
\href{https://arxiv.org/abs/2508.14888v3}{arXiv:2508.14888v3}.
\bibitem{Project} Real quadratic class number project,
\emph{Prime ideals in short logarithmic intervals in real quadratic
fields}, internal working paper, 16 December 2026.
\bibitem{WL} T.-Z. Wang and X. Li,
\emph{Short Dirichlet polynomials and exponential sums over primes in number fields},
\href{https://arxiv.org/abs/2612.30274v1}{arXiv:2612.30274v1}.
\end{thebibliography}
\end{document}